\documentclass[11pt,a4paper]{article}
\usepackage[margin=24mm,headheight=15pt]{geometry}
\usepackage{amsmath,amssymb,amsthm,fancyhdr,xcolor,hyperref}
\definecolor{ink}{RGB}{22,48,79}\definecolor{sea}{RGB}{0,100,104}
\hypersetup{pdftitle={Minimal obstructions to one-sided decay with identical endpoint ranks},pdfauthor={Atsuo Sadahiro},pdfsubject={Harmonic analysis and sampling},colorlinks=true,urlcolor=sea,linkcolor=sea,citecolor=sea}
\newcommand{\sect}[1]{\clearpage{\color{ink}\sffamily\LARGE\bfseries #1\par}\medskip}
\newcommand{\sub}[1]{\par\medskip{\color{sea}\sffamily\bfseries #1\par}}
\newcommand{\R}{\mathbb R}\newcommand{\C}{\mathbb C}\newcommand{\Z}{\mathbb Z}
\newcommand{\diag}{\operatorname{diag}}\newcommand{\spn}{\operatorname{span}}
\newcommand{\dd}{\,d}
\begin{document}
{\color{ink}\LARGE\bfseries Minimal obstructions to one-sided decay\\[3pt] with identical endpoint ranks\par}
\medskip
{\large Atsuo Sadahiro}\quad {\small \href{https://orcid.org/0009-0007-0245-0426}{ORCID 0009-0007-0245-0426}}\par
\sub{Abstract}
We study the decay of Fourier samples on shifted lattices for a common smooth nonnegative weight on two spectral bands. For each integer $p \ge 1$, we construct two families of $10p+3$ lattices. Their endpoint matrices have equal rank on every corresponding row subset, and both matrices have full row rank away from the endpoints. In the first family, simultaneous exponential decay in the positive direction is impossible, yet deleting any one lattice permits eventual exact zeros on all remaining lattices. In the second family, one weight gives eventual zeros on all positive tails, but simultaneous exponential decay in both directions is impossible. Allowing signed weights gives exact two-sided zeros in both families for $p \ge 2$. For $p=1$, even signed weights cannot give simultaneous two-sided exponential decay.

\sub{The model}
Fix $0<A<B$. An admissible $g\in C^\infty_c(\R)$ is nonnegative and has support with minimum $A$ and maximum $B$. Interior gaps are allowed. Set
\[
 F(x)=i\,\operatorname{sgn}(x)g(|x|),\qquad
 f(t)=\frac{1}{2\pi}\int_{\R} F(x)e^{itx}\dd x .
\]
Equivalently $F(x)=iv(|x|)/x$ off zero, with $v(u)=u g(u)$ on the positive band. A row $z=e^{it}$ represents $t+2\pi\Z$. Call it exceptional if $f(t+2\pi n)=O(e^{-cn})$ as $n\to+\infty$ for some $c>0$. A weight is shared by all rows in a given test. It may change when rows are removed.

\sub{Theorem 1}
For each integer $p\ge1$ take $A=(4p-1)/2$, $B=(18p+1)/2$, $d=7p$ and $k=11p$. There are two labelled families of $10p+3$ rows with the following properties.
\begin{enumerate}
\item No admissible weight makes all rows of the first family exceptional. Every proper subset admits a weight for which all its sufficiently late samples are zero.
\item A single weight makes all sufficiently late samples of the second family zero. For every weight making all its rows exceptional, at least one row fails to decay exponentially as $n\to-\infty$.
\item For every subset $S$ in either family, the rank of the strict endpoint matrix with rows $(z^j,z^{j-k})_{1\le j\le d}$ is
\[
 |S|-\mathbf 1_{\{E\subseteq S\}},
\]
where the same $9p+1$ labels form $E$. On every open cell the full matrix of active translates has independent rows in both families. Only $p$ offsets move, each by $2\pi/(24p)$.
\end{enumerate}
Thus even all subset ranks leave the full-family decision open. The claim concerns inclusion minimality at varying bandwidth. It gives no recovery or stability estimate.

\sect{1 \quad The configurations and the comparison}
Put
\[
 U=1-3x+4x^2,\quad V=4-3x+x^2,\quad R=x^{11}U-V,
 \quad T=1+3x+5x^2+3x^3+x^4.
\]
Choose any $9p+1$ roots of $R(z^p)$ for $E$. The two roots of $U$ have modulus $1/2$ and $V$ is its reverse. On the circle $x^{11}U/V$ has argument derivative equal to 11 plus the two positive terms $(1-|a|^2)/|x-a|^2$ for roots $a$ of $U$. It winds 13 times, so there are $13p$ distinct choices of nodes before selection.

Write $\xi_j=e^{2\pi i j/24}$ and $(\alpha,\beta,\gamma)=2\pi(2,10,16)/24$. The other rows $K$ are
\[
 a_l=e^{i(\alpha+2\pi l)/p}\quad(0\le l<p),\qquad
 y=e^{i\beta/p},\quad b=e^{i\gamma/p}.
\]
In the second family replace $2$ by $3$ in $\alpha$ only. Substitution gives $R(\xi_j)T(\xi_j)\ne0$ for $j=2,3,10,16$.

\sub{Why the comparison matters}
At either configuration the spectral length is $2(B-A)=14p+2$ and the number of rows is $10p+3$. The row count divided by the spectral length tends to $5/7$. There is a nonzero smooth complex spectrum supported strictly inside the bands whose samples vanish on every two-sided row. Indeed, over a short open interval avoiding projected endpoints there are $14p+2$ active translates. Take a constant null vector of their phase matrix and multiply it by a smooth bump on that interval. This construction leaves the constrained class of Theorem 1.

Classical periodic nonuniform sampling uses shifted spectra and rank conditions for reconstruction \cite{vb}. Dokuchaev \cite{dok} treats determination from half of an oversampling sequence. Malman \cite{mal} studies spectral consequences of rapid decay on a continuous half-line. Our test concerns the existence of a sign-constrained spectrum with prescribed discrete tail behaviour. Boundary sign uniqueness is related to \cite{br}. We include the required argument.

Positive spanning is classical in convex geometry \cite{davis}. Here the five generators come from two fixed coefficient inequalities per frequency pair. Their effect on one-sided decay requires both the boundary lemma and a lifting argument. Simultaneous tiling \cite{kp} also tests one function against several lattices. Our rows use a common spacing, different offsets and opposite spectral signs on the two bands.

The companion paper \cite{p2} treats one offset and equally spaced offsets by interlacing. Even unbounded minimality by itself has a simple critical-width model, given in Section 9. The point here is the paired construction below the spectral length, with identical subset ranks and an obstruction that survives the availability of unrestricted null vectors.

\sub{Proof guide}
Sections 2--4 establish the analytic tools. Sections 5--9 prove Theorem 1 by polynomial factorization, interpolation and sign certificates. No numerical tolerance enters the proof.

\sect{2 \quad Boundary values and forced zeros}
We work with $A+B=k$, $B-A=d+1$ integral. Write $Z=\diag(z_r)$ and $T_A=\diag(e^{it_r A})$ on the rows in use. For a real pair $c=(u_j,w_j)_{0\le j<l}$ let
\[
 P_r(c)=\sum_{j=0}^{l-1}(z_r^ju_j-z_r^{j-k}w_j),\qquad M=iT_A P .
\]
For $0<s<1$ use $l=d+1$, $u_j=g(A+s+j)$ and $w_j=g(B-s-j)$. Periodizing gives
\[
 X_r(s)=2\pi e^{-it_rs}\sum_{n\in\Z} f(t_r+2\pi n)e^{-2\pi in(A+s)}
       =(Mc(s))_r .
\]
Indeed tiling the frequency line gives these Fourier coefficients after multiplication by $e^{it_rs}$. We have $X(s+1)=Z^{-1}X(s)$ and $X(-s)=\overline{X(s)}$ since $2A$ is integral and $f$ is real. If all rows are exceptional, $X$ extends holomorphically to a common upper strip, smoothly up to its boundary.

\sub{Boundary lemma}
Let $G$ be holomorphic in an upper half-disc, smooth and flat at the origin up to the diameter. If the values on each half of the diameter lie in a closed half-plane through zero, possibly different on the two sides, then $G=0$.
Choose angles $\alpha_\pm$ rotating each side by $-\alpha_\pm$ into the closed upper half-plane. For $0<\arg w<\pi$ put
\[
 J(w)=G(w)\exp\left(-i\alpha_+
       -(\alpha_--\alpha_+)\log(w)/\pi\right).
\]
This remains flat by polynomial growth of the multiplier. Integrate $J(w)w^{-2N}$ on a half-annulus and shrink the inner circle. For small $a>0$,
\[
 0\le\int_{-a}^a\Im J(s)|s|^{-2N}\dd s
 \le\pi a^{1-2N}\sup_{|w|=a,\ \Im w\ge0}|J(w)|.
\]
A positive value inside $|s|<a/2$ contradicts this as $N\to\infty$. Reflection across the resulting real interval gives a holomorphic extension flat at zero, hence zero.

\sub{First consequence}
Let $L$ annihilate the strict endpoint matrix. Near zero, $LT_A^{-1}X$ has only the two starting terms on the right and two ending terms on the left. On the left use $X(s)=ZX(1+s)$, so the surviving indices are $d+1$ instead of $0$. These terms are flat and on each side lie in the cone of two fixed complex numbers. The lemma applies. Translating by $0,\ldots,m-1$ for $m$ distinct rows and using the Vandermonde matrix in $z_r^{-1}$ shows $X_r=0$ whenever $L_r\ne0$. Thus all integer samples on those rows vanish.

\sect{3 \quad A sufficient condition on the quotient}
Partition the rows into $E$ and $K$. We seek zero samples at all integer indices on $E$ and at all sufficiently large positive indices on $K$. Now restrict $M,Z,T_A$ to $K$. Define
\[
 C_l=\{c\ge0:P_E(c)=0\},\quad V_l=\spn_{\R} C_l,\qquad
 W=\spn_{\C} M\iota C_d ,
\]
where $\iota$ prepends a zero pair and $\kappa$ appends one. Let $\Pi$ denote the quotient by $W$ in $\C^K$.

\sub{Lemma 2}
Suppose $C_{d+1}$ contains a pair with $u_0,w_0>0$ and
\[
                 \Pi M C_{d+1}=\C^K/W. \tag{1}
\]
Then the desired weight exists. In particular with $E$ empty, full row rank of the strict endpoint matrix suffices, since then $C_d$ is the entire nonnegative orthant and $W=\C^K$.

\sub{Analytic coordinates}
First allow independent nonnegative amplitudes on the two bands. On $0<s<1$ the periodization to control is $Y(s)=D(s)Mc(s)$ with $D(s)=\diag(e^{it_rs})$. Its coefficient $[Y]_n=\int_0^1Y(s)e^{2\pi ins}\dd s$ equals $2\pi e^{2\pi inA}(f(t_r+2\pi n))_r$. The two amplitudes on a cell multiply $i$ at $A+s+j$ and $-i$ at $-B+s+j$, respectively. Near the seam use signed $s$, so the two matrices after factoring out $D(s)$ are $M_+=M$ and $M_-=ZM$. Then
\[
 M_+\iota=M_-\kappa=M_I,\quad
 M_-(c^\#)=\overline{M_+c},\quad M_I(c^\#)=\overline{M_I c},
\]
where $\#$ reverses the list and exchanges the entries of each pair. Indeed $P_r(c^\#)=-z_r^{l-1-k}\overline{P_r(c)}$ for real inputs of length $l$, and $2A=k-d-1$. Reversal preserves each cone, so $\bar W=W$.

Let $P_W,Q$ be orthogonal projections onto $W,W^\perp$. For $w=e^{2\pi is}$ put $\phi=\exp(-(1-w)^{-1/2})$ with the principal branch. It is smooth on the closed disc, flat at 1 and holomorphic inside. Choose a smooth periodic invertible diagonal $B$ with Fourier degrees bounded below in powers of $w$, such that $B-D=\phi^2 H$ near zero for smooth $H$.

To see this, continue the local phases of $D$ smoothly around the circle by cutting them off. For each entry cut off its local holomorphic germ on the closed disc, obtaining $B_1$ equal to the germ near 1. Extend $(\bar\partial B_1)/\phi^2$ smoothly with compact support to the plane, zero near 1. Its Cauchy transform with kernel $1/(\pi w)$ gives a smooth solution $U_0$ of the $\bar\partial$ equation. Then $B_1-\phi^2 U_0$ is holomorphic inside. The desired boundary entry minus this function, divided by $\phi^2$, is smooth. Approximate that quotient uniformly by a Laurent polynomial and multiply back. Error below $1/2$ preserves invertibility.

\sect{4 \quad Proof of Lemma 2}
\sub{Matching the boundary data}
We use the chart $s<0$ for the point $1+s$ near the left of zero. The amplitude of index $j$ on this side meets index $j+1$ on the right, for $0\le j<d$, on both bands. Thus a common smooth list of length $d$, extended on the right by $\iota$ and on the left by $\kappa$, matches every interior derivative. Flat additions on either side preserve this matching and leave both outer edges flat.

Choose $c_0$ in the relative interior of $C_d$, invariant under $\#$ by averaging. By (1) choose $c_*$ in the relative interior of $C_{d+1}$ with $Mc_*\in W$, adding to any relative interior point a cone element cancelling its quotient. Relative interior means strict positivity in all coordinates that can be positive. Near $s=0$ use as seed
\[
 c_{\rm seed}=
 \begin{cases}
 \iota c_0+\delta(s)c_* & s>0,\\
 \kappa c_0+\delta(-s)c_*^\# &s<0,
 \end{cases}\qquad \delta(s)=\exp(-s^{-1/4})\quad(s>0).
\]
Join these inside the interval by smooth convex combinations in the relative interior. The shifts match all interior jets. Set $A_0=B(P_W+\phi Q)$. Then $F_0=A_0^{-1}Y_{\rm seed}$ is smooth across the seam, since the seed outputs after removing $D$ lie in $W$ there, with matching jets, and $B^{-1}D=I+\phi^2 H_1$ for smooth $H_1$.

\sub{Lifting both parts of the real correction}
For $s\ne0$ near the seam,
\[
 A_0^{-1}D=(P_W+\phi^{-1}Q)(I+\phi^2H_1).
\]
The apparent singularity disappears on $W$. We arrange that the conjugate part of each correction enters precisely this subspace.

Complexify $V_{d+1}$ and extend $M_\pm$ complex linearly. Conjugation of a lifted input is taken in its original real coordinates. We can choose complex linear lifts $L_\pm$ with
\[
 M_\pm L_\pm=I,\qquad M_\pm\overline{L_\pm \xi}\in W .
\]
On $W$ choose a complex basis from $M_I V_d$ and lift it by common real preimages using $\iota,\kappa$. For a basis vector $e$ of $W^\perp$ take real $u,v$ with $QM_\pm u=e,\ QM_\pm v=ie$ by (1) and symmetry. Lift by $(u-iv)/2$ and subtract the excess in $W$ using the common lifts. Indeed
\[
 QM_\pm (u-iv)/2=(e-i^2e)/2=e,\qquad
 QM_\pm (u+iv)/2=(e+i^2e)/2=0 .
\]
The common lifts have their conjugate images in $W$, because their basis preimages are real. This proves both lift identities for arbitrary complex linear combinations.

For a smooth periodic vector $X_0$ add the real correction $\beta+\bar\beta$ with $\beta=L_\pm D^{-1}A_0 X_0$. The change in normalized output is $X_0+S\bar X_0$ with $S$ smooth. Indeed the conjugate term after $M_\pm$ lies in $W$, where $A_0^{-1}D$ extends smoothly. The two lifts match on $P_WX_0$ after the index shift. Other terms contain $\phi$ or its conjugate and are flat. Away from the seam use the plus lift in the original chart. Patch corrections by a smooth real partition of unity, preserving the identity term.

\sect{4 continued \quad Removing the Fourier tail}
\sub{Control of the seam}
More explicitly $D^{-1}A_0=P_W+\phi Q+\phi^2 H_2$ for smooth $H_2$ near zero. The term $L_\pm P_W$ comes from a single map with values in the complexification of $V_d$ before applying the two shifts. The other terms are flat. For $s\ne0$ in the local chart the matrix in the conjugate term is
\[
 S=A_0^{-1}D M_\pm \overline{L_\pm D^{-1}A_0}.
\]
Here $M_\pm\overline{L_\pm D^{-1}A_0}$ maps into $W$ before the left factor acts. Its jets agree by the common lifts. On $W$ the left factor is $I+\phi^2 P_W H_1+\phi QH_1$. This gives smoothness across zero without dividing an arbitrary flat function by $\phi$.

\sub{A real-linear equation on sequences}
Take $X_0=\sum_{\ell\ge N}x_\ell w^{-\ell}$ and solve
\[
 x_n+\sum_{\ell\ge N}[S]_{n+\ell}\bar x_\ell=-[F_0]_n,\qquad n\ge N.
\]
Here $[S]_j=\int_0^1 S(s)w^j\dd s$. The index $n+\ell$ comes from conjugating $w^{-\ell}$. The real-linear sum maps $\ell^1$ to $\ell^1$ with weight $(1+n)^a$ with norm bounded by $\sum_{n\ge N}(1+n)^a\sup_{j\ge n}\|[S]_j\|\to0$ for each fixed integer $a\ge0$. Invert first at $a=0$ by a Neumann series. Substitution gives $X_0\to0$ in every smooth norm. 
\sub{Positivity and the final weight}
More precisely the $\ell^1$ norm is at most $2\sum_{n\ge N}|[F_0]_n|$ once the unweighted operator norm is below $1/2$. Each higher weighted norm is bounded by the corresponding tail of $F_0$ plus the weighted operator bound times this unweighted norm.

Near the seam the common term changes only positive coordinates of $c_0$ and the rest is $O(|\phi|\|X_0\|_\infty)$ with $|\phi|=o(\delta)$. Indeed $|\phi|\le\exp(-c|s|^{-1/2})$ for some $c>0$ near zero. Every permitted coordinate has a positive lower bound times $\delta$ there. All other coordinates stay zero since the correction is in $V_{d+1}$. On the remaining compact interval strict positivity on the permitted coordinates gives a uniform margin. The edge hypothesis ensures that both outer amplitudes occur.

The lower Fourier bound for $B$ passes to $A_0$ since $\phi$ has only nonnegative powers. If $A_0$ has no powers below $-J$, multiplication back gives $[Y]_n=0$ for $n\ge N+J$. Every pair remains in the real kernel of $P_E$, so all integer samples on $E$ stay zero. Averaging the spectrum with $\overline{F(-x)}$ takes real parts of samples and restores a common weight. This proves the lemma.

\sect{5 \quad The endpoint matrix and the cone}
Represent a pair by polynomials $X,Y$ in $z$ with coefficients $u_j,w_j$. After removing a common row factor and flipping column signs the strict endpoint equations read $z^k X=Y$ with degrees at most $7p-1$. At nodes of $E$ this implies
\[
 X V(z^p)-Y U(z^p)=0 .
\]
The degree is at most $9p-1$, so even $9p$ nodes force an identity. Coprimality gives
\[
 (X,Y)=(U(z^p),V(z^p))P(z),\qquad \deg P\le5p-1 .
\]
Thus any $9p$ base rows have rank $14p-5p=9p$. Additional rows act on this kernel as evaluations times nonzero factors $R(z^p)$. Any $p+2\le5p$ of them are independent there. This proves the subset rank formula by extending smaller base subsets to $9p$ rows. After deleting any base row, Lemma 2 with empty forced set gives eventual zeros. With the base intact, Section 2 forces all its rows to vanish identically whenever all rows are exceptional, since deleting any one base row leaves the rank unchanged.

For the actual $d+1$ pairs the bound on $\deg(XV(z^p)-YU(z^p))$ becomes $9p$. All $9p+1$ base rows suffice. Now $\deg P\le5p$. In particular, on each open cell the full complex matrix has nullity $5p+1-(p+2)=4p-1$ and row rank $10p+3$ in both families. Thus every subset has full row rank away from the seam. Nonnegativity separates by residues of the degree modulo $p$. Write $x=z^p$. For a residue with polynomial $a+bx+cx^2+ex^3+fx^4$, nonnegativity after multiplication by both $U,V$ gives
\[
 b\ge3a,\quad e\ge3f,\quad c\ge\max(3b-4a,3e-4f),\quad
 3c\le\min(e+4b,b+4e).
\]
Consequently $5\max(b,e)\le3c\le5\max(b,e)$, forcing a nonnegative multiple of $T$. Direct multiplication verifies the converse.

Only residue zero allows a fifth degree term. Write this part as $P_0(x)+s xT(x)$ with $\deg P_0\le4$. The possible coefficient vectors of $P_0$ form exactly the cone on the columns of
\[
 C=\begin{pmatrix}1&3&5&3&1\\3&8&12&4&0\\5&12&16&0&0\\3&4&0&0&0\\1&0&0&0&0\end{pmatrix}.
\]
Indeed for $P_0=a+bx+cx^2+ex^3+fx^4$ the constraints where $xUT,xVT$ vanish are nonnegativity of
\[
 a,\ 4a-3b+c,\ 4b-3c+e,\ 4c-3e+f,\ c-3e+4f,\ e-3f,\ f .
\]
The columns satisfy them, and $C^{-1}$ gives the last, sixth, fifth, third and second forms divided respectively by $1,4,16,16,4$. Large $s$ handles all other coordinates. Every column has positive constant term, giving the edge hypothesis of Lemma 2.

\sect{6 \quad Two residual coordinates}
For $z=e^{it}$ in $K$, divide the output $M$ in Section 3 by
\[
 h_z=i e^{it A} z^{-k}R(z^p)z^p T(z^p).
\]
This is nonzero and $h_z e^{-i(p-1)t/2}$ is real, by reversal of $T$ and anti-reversal of $R$. The embedded interior has factors $z T(z^p)\sum_{j=0}^{p-1} c_j z^j$, so the normalized complex space $W$ consists of evaluations of $1,z^{-1},\ldots,z^{-(p-1)}$. The allowed multiples of $xT$ and the remaining residue terms vanish in the quotient.

Write $C_\nu(x)$ for the polynomial with coefficients in column $\nu$ of $C$, in ascending order. The five remaining vectors have normalized entries
\[
 D_{j\nu}=\frac{C_\nu(\xi_j)}{\xi_j T(\xi_j)}\qquad (z^p=\xi_j).
\]
For normalized values $Y$ define
\[
 \lambda_l(z)=p^{-1}\sum_{j=0}^{p-1}(a_l/z)^j,\qquad
 L_z(Y)=Y_z-\sum_l\lambda_l(z)Y_{a_l}.
\]
These are the interpolation residuals at $y,b$. They identify the quotient with $\C^2$. On the five columns of the first family their values times six are
\[
 u=6(D_{10}-D_2),\qquad v=6(D_{16}-D_2).
\]
For $t_l=(\alpha+2\pi l)/p$, $\lambda_l(e^{it})e^{i(p-1)(t-t_l)/2}$ is real. Thus after undoing normalization, $e^{i(p-1)t/2}L_{e^{it}}$ has real coefficients. Set $\theta=(\gamma-\beta)(p-1)/(2p)\in[0,\pi/4)$. The geometric sum gives
\[
 \frac{\lambda_l(y)}{\lambda_l(b)}
 =e^{i\theta}\frac{\sin((\beta-\alpha-2\pi l)/2)}{\sin((\gamma-\alpha-2\pi l)/2)}
 \frac{\sin((\gamma-\alpha-2\pi l)/(2p))}{\sin((\beta-\alpha-2\pi l)/(2p))}
 =e^{i\theta}r_l,\quad r_l>0.
\]
Each sine ratio is positive since $\alpha<\beta<\gamma<\alpha+2\pi$.

Deleting $a_l$ leaves the single quotient coordinate $L_y-e^{i\theta}r_l L_b$. Thus after any one deletion in $K$ the column images, up to a common nonzero factor, are
\[
 Z_0=(1-r)u-r e^{i\theta}v,\quad 0\le r\le1,
\]
where $r=r_l/(1+r_l)$ or an endpoint for deletion of $y$ or $b$. With all rows present, $3L_y+4e^{i\theta}L_b$ has real coefficients in original coordinates up to one common phase. All are nonzero since $3r_l+4>0$.

\sect{7 \quad Positive relations and separation}
Put $s=\sqrt3$. On columns $1,2,4,5$ form the matrix with rows $(\Re u_j,-\Im u_j,\Re v_j,-\Im v_j)$. Direct substitution gives
\[
 B_0=\begin{pmatrix}
 -6s&0&-3s-3&-3s-3\\-16s&4s&-14-8s&-10s-12\\
 8s&-4s&-2+4s&10s\\0&4s&6&-4+2s
 \end{pmatrix},\qquad \det B_0=6912(s-1).
\]
Let $p_1,p_2,p_3$ be the strictly positive rows of
\[
 P=\begin{pmatrix}
 204-92s&-18+66s&117+45s&135+123s\\
 84+156s&36&135+117s&99+117s\\
 -192+168s&180&216+126s&36+126s
 \end{pmatrix}.
\]
Then
\[
 PB_0=432\begin{pmatrix}-1&4&0&0\\0&0&-1&4\\0&0&-5&3\end{pmatrix}.
\]
The positive row $r p_1+(1-r)((\cos\theta-\sin\theta)p_2+\sin\theta\,p_3)$ annihilates the four entries of $Z_0$. Invertibility of $B_0$ shows they span the plane over $\R$. Adding multiples of this relation makes any representation nonnegative. Thus Lemma 2 applies after each deletion in $K$.

For the full system put $Y=3u+4e^{i\theta}v$, $t=\tan(\theta/2)\le5/12$. The coefficients of $(1+t^2)\Re((1-10i)\overline{Y_1}Y_j)/12$ in ascending order are
\[
 \begin{pmatrix}
 285+84s&216+72s&69+12s\\
 1168+176s&1440+1224s&664+176s\\
 6228+1912s&1872+1896s&540+616s\\
 604-88s&-1296+408s&-620+632s\\
 1032-504s&720-408s&-336-168s
 \end{pmatrix}.
\]
The first three rows are positive. Bounding only the negative terms at $5/12$ gives lower bounds $64+82s$ and $2921/3-3199s/6$ in the last two.

If all rows are exceptional, the base vanishes by Section 5. Apply the real row of Section 6 to the boundary vector on $K$. On the right its values lie in a fixed half-plane by the displayed inequalities. They are bounded in modulus by a constant times the constant coefficient of $P_0$, since each generating column has positive first entry. This coefficient equals $u_0=g(A+s')$ at distance $s'>0$ from the seam, so the boundary value is flat. On the left use conjugation. The boundary lemma forces zero, contradicting strict separation wherever $g(A+s')>0$ arbitrarily near the edge.

\sect{8 \quad The matched family and scope}
With $\alpha=2\pi(3/24)$ take the two quotient rows $D_3-D_{16}$ and $D_{10}-D_{16}$. Stack their real parts followed by their imaginary parts to give a real $4\times5$ matrix. Its signed maximal minors, with sign $(-1)^{j-1}$ for the omitted column $j$, are the entries of
\[
 \frac1{441}
 \begin{pmatrix}
 9856&-4032&-4608&5184\\
 256&496&736&-240\\
 -1160&1060&544&-220\\
 2456&1892&1152&1252\\
 1376&2960&2752&432
 \end{pmatrix}
 \begin{pmatrix}1\\\sqrt2\\\sqrt3\\\sqrt6\end{pmatrix}.
\]
Each is positive, as follows by bracketing the three radicals between consecutive thousandths. The signed minors give a positive kernel vector and the rank is four. The cone fills the quotient, proving existence by Lemma 2.

\sub{Why the negative tails cannot all decay exponentially}
Suppose that in the second family every row decays exponentially in both directions. Then the vector $X(s)$ of Section 2 extends across the real axis to a strip by absolute convergence. The base rows vanish by Section 5. To avoid confusion with the pair polynomials write $X_K(s)$ for its remaining components.

For $0<s<1$ the two residuals of Section 6 applied to $(X_z(s)/h_z)_{z\in K}$ are fixed linear functions of the coefficient vector of $P_0$. Write that vector as $C\mu(s)$ with $\mu\ge0$. Since the first row of $C$ has entries at least one,
\[
 \sum_\nu\mu_\nu(s)\le P_0(0)=g(A+s).
\]
Thus each residual is $O(s^m)$ from the right for every $m$, since $g$ is smooth and zero to the left of $A$. No analytic dependence of $\mu$ is needed. Analyticity makes them identically zero. Translate each identity by integers and use the Vandermonde argument in Section 2. The two residuals together involve every row, since the interpolation coefficients $\lambda_l(y)$ and $\lambda_l(b)$ of Section 6 never vanish. Hence $X_K$ also vanishes identically.

At a fixed $s$ with $g(A+s)>0$, the full polynomial of Section 5 must now vanish on $K$. Write it as
\[
 P(z)=P_0(x)+a x T(x)+T(x)\sum_{j=1}^{p-1}c_j z^j,\qquad x=z^p ,
\]
with real coefficients. Evaluation at all $p$ roots of $z^p=\xi_3$ forces each $c_j=0$ and $P_0(\xi_3)+a\xi_3T(\xi_3)=0$, since the evaluated polynomial in $z$ has degree below $p$ and $T(\xi_3)\ne0$. The other two nodes give the same equation at $\xi_{10},\xi_{16}$. Thus the real polynomial $P_0(x)+a xT(x)$ of degree at most five has six distinct roots, including their conjugates. This contradicts its positive constant coefficient and proves Theorem 1.

\sect{9 \quad What the constraints change}
\sub{A signed comparison with the same band edges}
Allow a real smooth weight with either sign, keeping both endpoints and the same odd imaginary spectrum. For either family all two-sided samples can then vanish for $p\ge2$. At $p=1$ even simultaneous exponential decay in both directions is impossible.

Indeed, if all samples vanish, the base factorization of Section 5 applies directly to the periodizations. The real polynomial $P$ of degree at most $5p$ must vanish at the $p+2$ nodes of $K$ and their conjugates. These $2p+4$ points are distinct, as is seen by taking their $p$th powers and comparing the three groups with their conjugates. The real nullity is $\max(0,3p-3)$. For $p=1$ this gives injectivity of the real matrix $H=(\Re M;\Im M)$ (vertical stacking) on all real cell inputs, with $M$ taken on all rows. Indeed a vector in its kernel satisfies the same factorization without any sign hypothesis.

Suppose now that all tails decay exponentially in both directions at $p=1$. Section 2 gives a strip extension of $X$ without using positivity. For $0<s<1$,
\[
 c(s)=(H^\top H)^{-1}H^\top\binom{\Re X(s)}{\Im X(s)} .
\]
The right side is real analytic through zero. Its first coordinate agrees on the right with $g(A+s)$, flat at zero by smooth support. It therefore vanishes on a right neighbourhood, contradicting the lower endpoint. This argument needs no sign condition on either side of the seam.

For $p\ge2$ choose $P(z)=\prod_{\zeta\in K}(z-\zeta)(z-\bar\zeta)$. Its constant term is one. Use the coefficients of $(U(z^p)P,V(z^p)P)$ as independent real amplitudes on the cells in Section 3, all multiplied by a smooth bump positive on $(0,1/3)$ and zero elsewhere, flat at both ends. The periodizations vanish. Averaging with the conjugate reflection gives a real shared weight. Its two edges persist because the original two starting coefficients are $1$ and $4$ and the reflected cells occupy a disjoint parameter interval $(2/3,1)$. Thus nonnegativity alone changes the two-sided decision for these $p$ even within the class of shared real weights.

\sub{A simpler benchmark at critical length}
Let $m\ge3$ be odd, $A=m/2$, $B=m$, and take the $m$ equally spaced offsets $2\pi j/m$. Their union has step $2\pi/m$. Periodization modulo $m$ gives disjoint open arcs $(0,m/2)$ and $(m/2,m)$. At their seam the boundary sum is flat with just one fixed ray on each side. Section 2, rescaled, rules out joint exponential decay. At an endpoint modulo 1 the interior integer indices occupy exactly $m-1$ distinct residues modulo $m$, since the two omitted seam classes have different fractional parts. After deleting a row the resulting Fourier minor is invertible by the cofactor formula. The full-rank sufficiency argument extends here directly: at each point select a local full-rank set of interior lifts, take a smooth partition of unity on the circle, and combine the corresponding complex right inverses. Taking the sum of each correction and its conjugate gives the smooth matrix $S$ of Section 4 with $A_0=I$. Start from a weight positive inside and support corrections on compact interior lifts. All other steps are unchanged. Thus minimality alone does not isolate the stronger rank comparison.

\sub{Limits}
Theorem 1 gives no bound on the onset of eventual vanishing. The rank comparison covers the strict endpoints and the open cells. It does not assert equality of the actual matrices, their singular values or their positive cones. The general decision problem for an arbitrary configuration remains open here.

\sect{10 \quad Verification and references}
\sub{Verification record}
The proof uses the displayed identities, with no partition of a continuous parameter domain. A symbolic check reconstructs the cone and the two matrices of Section 7 from the three evaluation points. A second check reconstructs the signed minors in Section 8. For $p=1$ a rank computation checks all 8,192 subsets of each family. It also checks the rank after each single deletion in both families for one choice of base nodes for each $p=1,\ldots,8$. A separate diagnostic checks the two lift identities and the conjugate Fourier index in Lemma 2. The signed comparison also has a cell rank and real evaluation check at both configurations for $p=1,\ldots,8$. The additional real-matrix checks cover all 286 base choices in each 13-row system. One 43-row example has a smallest nonzero singular value near $7.67\cdot10^{-9}$ for the real cell matrix, as checked at 70-digit precision. A fixed absolute threshold of $10^{-8}$ misses this direction. These floating-point tests do not construct an infinite tail or certify the continuous estimates.

\sub{Relation to the companion paper}
The normalization here fixes $q=1$ and absorbs the factor $1/x$ into the positive-band amplitude. The one-lattice statements of \cite{p2} motivate the problem. Sections 2--4 supply the boundary and construction arguments used here independently of that manuscript.

\sub{AI use and verification}
OpenAI ChatGPT generated the arguments, manuscript and checks. Independent verification of the proof and a full assessment of priority remain open.
\end{document}